\documentclass[11pt,a4paper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=28mm,top=26mm,bottom=27mm]{geometry}
\usepackage{xcolor}
\definecolor{ink}{HTML}{194560}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={Short relations, cumulants and precise deviations for lacunary sums},
pdfauthor={Brice Pouly}]{hyperref}
\allowdisplaybreaks[1]
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}

\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}

\newcommand{\E}{\mathbb E}
\newcommand{\Pp}{\mathbb P}
\newcommand{\N}{\mathbb N}

\newcommand{\ind}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\subsect}[1]{\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\arp}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\newcommand{\T}{\mathbb T}

\newcommand{\cP}{\mathcal P}
\newcommand{\cR}{\mathcal R}

\newcommand{\tK}{\widetilde\kappa}
\newcommand{\kt}{\kappa}

\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\diam}{diam}
\DeclareMathOperator{\Rea}{Re}
\begin{document}
\begin{center}
{\LARGE\bfseries Short relations, cumulants and precise deviations for lacunary sums\par}
\vspace{12pt}
{\large Brice Pouly\par}
\vspace{5pt}
{\small Research and writing with substantial assistance from OpenAI language models.\par}
\end{center}

\begin{abstract}
For a lacunary cosine sum we compare a tail probability
with the probability obtained by making the phases independent.
If the frequency ratio tends to an algebraic number $\eta>1$,
let $w$ be the least sum of absolute coefficients of an integer
polynomial vanishing at $\eta$. At the scale of bounded sums
of $w$th powers of the weights we give the correction factor,
with error bounded by a constant times the largest weight.
The estimate holds for every Fourier coefficient of the tail
event, uniformly in its index. We also obtain a local version
on arbitrarily short arcs for which the high frequencies
have diverging variance. The correction depends on
the actual residues of the shortest polynomial relations.
We also characterise when every fixed cumulant differs from
its independent counterpart by a bounded amount. An explicit
construction answers a question of Aistleitner, Kabluchko
and Prochno for each prescribed algebraic ratio limit.
For approximation to $\eta^k$ the necessary and sufficient
error allowance, among nondecreasing allowances, is growth
faster than every power of $k$.
\end{abstract}

\section{Three sequences with ratio limit two}

Take $x$ uniformly on the circle $\T=\R/\Z$ and put
\[
             S_n(x)=\sum_{k=1}^n\cos(2\pi a_k x).
\]
How does the probability of a large value change if the integer
frequencies $a_k$ are perturbed by a small amount? Consider
\[
        2^k,\qquad 2^k+1,\qquad 2^k+k .
\]
Let $\widetilde S_n$ have independent uniform phases in
the $n$ terms. For fixed $t>0$ put
\[
      L(t)=\log I_0(t),\qquad I_0(t)=\int_\T e^{t\cos(2\pi x)}\,dx,
      \qquad y_n=n L'(t n^{-1/3})\sim\tfrac12t n^{2/3}.
\]
In the order of the three examples we will prove that
\begin{equation}\label{examples}
 \frac{\Pp\{S_n\ge y_n\}}{\Pp\{\widetilde S_n\ge y_n\}}
   \ \longrightarrow\ 
                 \exp(t^3/8),\qquad I_0(t^3/8),\qquad 1 .
\end{equation}
The three limiting answers are strictly decreasing. The
calculation retains the integers $2a_k-a_{k+1}$. In the first
example these are zero. In the second the same nonzero
residue occurs at every step. In the third each occurs only
once.

There is a second question about independence. Write $\kt_m$
for the $m$th cumulant and $\tK_m=\kt_m(\cos(2\pi x))$.
For which frequencies does
\begin{equation}\label{ind}
                  \kt_m(S_n)-n\tK_m=O_m(1)
\end{equation}
hold for every fixed $m$? Even the third example in
\eqref{examples} fails this test. We will give a criterion,
construct frequencies satisfying it with any prescribed ratio
limit and determine how accurately one can approximate
a geometric sequence while doing so. The criterion and the
probability calculation both start with the Fourier expansion
of a product divided by its independent mean.

\subsection{Cumulants and the cost of perturbation}
We use $e(x)=\exp(2\pi i x)$ and normalised Lebesgue measure
on $\T$. The frequencies $a_i$ are positive integers.
A relation is a nonzero finitely supported integer vector $c$
such that
\[
        c\cdot a=\sum_i c_i a_i=0.
\]
We call $\|c\|_1=\sum_i |c_i|$ its mass. This counts repeated
terms with their multiplicity after opposite signs at the
same index have been cancelled. We take cumulants with the
convention $\kt_j(Y)=j![z^j]\log\E e^{zY}$.

\begin{thm}\label{finite-rel}
For each positive integer $m$ the following are equivalent.
\begin{enumerate}
\item Equation~\eqref{ind} holds at every order $j\le m$.
\item There are only finitely many relations of mass at most $m$.
\item For $j\le m$ each difference $\kt_j(S_n)-n\tK_j$ is
constant for all sufficiently large $n$.
\end{enumerate}
At the first mass with infinitely many relations the
corresponding difference tends to $+\infty$.
\end{thm}

For a transcendental limit $a_{i+1}/a_i\to\eta>1$ this gives
a short proof of \cite[Theorem A]{AKP}. For an algebraic limit
the authors of that paper ask for a simple explicit
construction satisfying \eqref{ind} at every order
\cite[Section 1.5, Problem 1]{AKP}.

\begin{thm}\label{cost}
Fix an algebraic real number $\eta>1$ and a nondecreasing
function $F\colon\N\to(0,\infty)$. There is a strictly
increasing sequence of positive integers with
\[
     a_{k+1}/a_k\to\eta,\qquad |a_k-\eta^k|\le F(k)
                      \quad\text{for all sufficiently large }k
\]
satisfying \eqref{ind} for every fixed order if and only if
$F(k)/k^C\to\infty$ for every $C>0$. In particular the
explicit formula \eqref{formula} below, with the parameter
$h_j=j+1$, works with errors $k^{O((\log\log k)^2)}$.
\end{thm}

\subsection{Fourier coefficients of the tail event}
Here is the weighted result giving \eqref{examples}.
Assume first that $a_1<a_2<\cdots$ and $a_{k+1}/a_k\to\eta>1$.
For a nonzero integer polynomial $P(X)=\sum_j p_j X^j$ set
$\|P\|_1=\sum_j|p_j|$. For $\eta$ algebraic put
\begin{equation}\label{wdef}
         w=\min_{P(\eta)=0}\|P\|_1,\qquad
 \cP=\{P\in\Z[X]:P(0)\ne0,\ P(\eta)=0,\ \|P\|_1=w\}.
\end{equation}
The minimum is over nonzero integer polynomials. We have
$w\ge3$ and $\cP$ is finite, as shown in
Section~\ref{relations}. For transcendental $\eta$ take any
fixed integer $w\ge3$ and $\cP=\varnothing$.

Use finite vectors of complex weights $u_i$, extended by
zero, and write
\[
 \delta=\max_i|u_i|,\quad W=\sum_i|u_i|^w,\quad V=\sum_i|u_i|^2,
\]
\[
 S(x)=\Rea\sum_i u_i e(a_i x),\quad
 K(z)=\sum_i\log I_0(z|u_i|).
\]
We allow the set of indices to vary with the weights.
The logarithms are continued from zero whenever $|z|\delta$
is sufficiently small. In the independent sum $\widetilde S$
the phases $e(a_i x)$ are replaced by independent uniform
points on the unit circle. Its log moment generating function
is $K$.

For an integer $p$ use $u^{[p]}=u^p$ if $p\ge0$ and
$u^{[p]}=\overline u^{\,|p|}$ otherwise, with $0^{[0]}=1$.
For $P\in\cP$ the residue at $i$ is $d_i(P)=\sum_j p_j a_{i+j}$.
Form the real trigonometric polynomial
\begin{equation}\label{Z}
      Z(x)=\sum_{P\in\cP}\frac{2^{-w}}{\prod_j |p_j|!}
              \sum_{i\ge1}\left(\prod_j u_{i+j}^{[p_j]}\right)
                             e(d_i(P)x).
\end{equation}
The two signs of each polynomial are included. We have
$\|\widehat Z\|_{\ell^1}\ll W$ by H\"older, with the convention
$\widehat f(b)=\int_\T f(x)e(-b x)\,dx$.

\begin{thm}\label{tail}
Fix $t>0$. Suppose along an array of weights that
$\delta\to0$, $W$ stays bounded and $V\to\infty$. Then
\begin{equation}\label{weighted}
 \sup_{b\in\Z}\left|
 \frac{\displaystyle\int_\T e(-b x)\ind_{\{S(x)\ge K'(t)\}}\,dx}
              {\Pp\{\widetilde S\ge K'(t)\}}
       -\widehat{\exp(t^w Z)}(b)\right|\ll\delta .
\end{equation}
The constant can depend on the sequence, $w,t$ and the
bound on $W$. At $b=0$ the main term is bounded away from
zero. Further,
\begin{equation}\label{saddle}
 \Pp\{\widetilde S\ge K'(t)\}
   =\frac{\exp(K(t)-tK'(t))}{t\sqrt{2\pi K''(t)}}
                               \left(1+O_t(\delta+V^{-1})\right).
\end{equation}
\end{thm}

The error in \eqref{weighted} uses the exact independent
probability. Dividing by the formula at $b=0$ gives all
Fourier coefficients of the law of $x$ conditional on the
rare event. For the left tail one may change every weight
to its negative.

At $\eta=2$, the shortest polynomials are $\pm(2-X)$.
Indeed a power of two is the sum of two powers of two only
by doubling a single power. Taking $u_k=n^{-1/3}$ on
$1\le k\le n$ gives
\begin{equation}\label{residue}
       Z(x)=\frac{1}{8n}\sum_{k=1}^{n-1}
                           \cos(2\pi(2a_k-a_{k+1})x).
\end{equation}
The first two examples follow at once from \eqref{weighted}.
For the third the residues $k-1$ give $\|Z\|_2=O(n^{-1/2})$
and $\|Z\|_\infty\le1/8$, so $\int_\T e^{t^3 Z}\to1$ as well.
On the other hand $(2-X)(1-X)^2$ gives a relation at every
translation for $a_k=2^k+k$, proving the failure of
\eqref{ind} by Theorem~\ref{finite-rel}.

\subsection{Looking inside a short arc}

Let $J$ be an arc of positive length $\ell\le1$ and
$\langle f\rangle_J=\ell^{-1}\int_J f(x)\,dx$.
Write $u^+$ for the vector obtained by retaining just the
weights at indices with $\ell a_i\ge1$. Use $S^+,K^+,V^+,Z^+$
for the corresponding quantities, and $S^-=S-S^+$.
At each lower frequency the cosine varies little on
the arc. Their values can still shift the threshold
by more than a standard deviation.

\begin{thm}\label{arcs}
Assume $\delta\to0$, $W$ bounded and $V^+\to\infty$.
Fix $x_J\in J$ and set $y=S^-(x_J)+(K^+)'(t)$.
Uniformly in the arcs, points $x_J$, integers $b$ and
$t$ in any fixed compact subinterval of $(0,\infty)$,
\begin{equation}\label{arcformula}
  \frac{\langle e(-b x)\ind_{\{S(x)\ge y\}}\rangle_J}
       {\Pp\{\widetilde S^+\ge(K^+)'(t)\}}
       =\langle e(-b x)\exp(t^w Z^+(x))\rangle_J+O(\delta).
\end{equation}
\end{thm}

For $J=\T$ we recover \eqref{weighted}. In
Section~\ref{arc-ex} we return to the three sequences
of \eqref{examples} on arcs of length $2^{-\alpha n}$
at the origin. There they have the same correction
factor, and the original threshold $y_n$ gives a
transition at $\alpha=t/2$ for $0<t<2$.

The proof below works more generally with only a Hadamard
gap and a separation hypothesis for short integer relations.
At $w=3$ this gives a version for \emph{every} Hadamard
sequence, with an explicit choice of residues. We also obtain
a necessary and sufficient condition for the quotient of
probabilities to tend to one for every admissible array.
Section~\ref{examples-section} treats rounded powers of
$\sqrt2$ and shows how to recover a weighted correlation
of two arbitrary sign sequences from one tail probability.

\subsection{Related results}

The integer relations in the moments of lacunary sums have
been used in particular in \cite[Section 2.4.1 and Appendix A]{AGKPR}
and in the cumulant analysis of \cite[Sections 2, 5 and 6]{AKP}.
Besides their Theorem A mentioned above, the latter authors
compute a quadratic sixth cumulant for $2^k+1$ and prove
eventual affinity of the cumulants for a class of linear
recurrences. We will recover the leading quadratic term
from the same polynomial that gives the middle answer in
\eqref{examples}. The characterisation in
Theorem~\ref{finite-rel} concerns all orders up to a given
one simultaneously. It applies without a gap condition.
The separation used for a transcendental limit below
is closely related to \cite[Lemmas 2.1 and 2.2]{AKP}.

Delbaen and Hovhannisyan \cite[Theorem 2.1]{DH} establish
mod-Gaussian convergence for triangular arrays of cosine
sums with maximum weight $d_n$ under, in particular,
$n^{1+\eps}d_n^3\to0$ for gaps $1<q\le2$, and a fourth
power in place of the third for $q>2$. Prochno and
Strzelecka \cite[Theorem 13]{PS} obtain a correction
from the first nonzero higher independent cumulant for
trigonometric polynomials under their gap conditions.
Theorem~1 of \cite{AFHM} gives a Gaussian approximation
to the moment generating function with cubic error in
the exponent, for equal weights and every Hadamard gap.
Their summand is $\sqrt2\cos(2\pi a_i x)$, and their
examples include isolated pairs and triples as well
as powers of two.
For general precise deviation results via analytic
comparison with an infinitely divisible law see
F\'eray, M\'eliot and Nikeghbali \cite[Theorem 4.3]{FMN}.
Our comparison keeps the full independent generating
function. Thus the arithmetic term can first arise at
an order higher than the first non-Gaussian term. It
can also be nonconstant in $x$ and need not converge
as the row varies.

For dilates of a trigonometric polynomial, Aistleitner, Fr\"uhwirth
and Prochno \cite[Theorems A and B]{AFP} compare tail
probabilities with Gaussian tails under a Diophantine
condition on pairs. The range in their Theorem A extends
up to $(1-\eps)\sqrt{2\log g_n}$ standard deviations with
$g_n\le n$. They explicitly distinguish the pure cosine
from this threshold phenomenon \cite[p.~3]{AFP}.
Here the observable is a single harmonic,
with arbitrary weights and phases. At weight $n^{-1/w}$
we reach order $n^{1/2-1/w}$ standard deviations. The
conclusions concern probabilities relative to the
independent model. They do not give a large deviation
principle at fixed positive levels of $S_n/n$.

\section{Short relations}\label{relations}

\subsection{A positive first contribution}

\begin{proof}[Proof of Theorem~\ref{finite-rel}]
For $j\ge0$ put
\[
 I_j(z)=\sum_{\ell\ge0}\frac{(z/2)^{j+2\ell}}{(j+\ell)!\,\ell!}.
\]
The coefficient of $e(jx)$ in $\exp(z\cos(2\pi x))$ is
$I_{|j|}(z)$ for every integer $j$. Expanding and extracting
the constant term gives
\begin{equation}\label{exact}
  \mathcal Q_n(z)=\frac{\E\exp(zS_n)}{I_0(z)^n}
   =\sum_{\substack{c\in\Z^n\\c\cdot a=0}}
                  \prod_{i=1}^n\frac{I_{|c_i|}(z)}{I_0(z)}.
\end{equation}
This holds as a formal identity. In each degree the sum
is finite. The zero vector contributes one. A relation
of mass $j$ contributes first in degree $j$, with
coefficient
\[
               \frac{2^{-j}}{\prod_i |c_i|!}\ \ge\ \frac{2^{-j}}{j!}.
\]
Padding with zeros does not change this power series.

If there are finitely many relations through mass $m$,
all the coefficients of $\mathcal Q_n$ through degree $m$ are
eventually constant. So are those of its logarithm.
Conversely let $j$ be the first mass with infinitely many
relations. The coefficients below $j$ stabilise. The
degree $j$ contribution from smaller masses also stabilises,
whereas that from mass $j$ tends to $+\infty$. The degree
$j$ coefficient of the logarithm is that of $\mathcal Q_n$ plus
a fixed polynomial in the lower coefficients. This proves
all the assertions since $j![z^j]\log \mathcal Q_n=\kt_j(S_n)-n\tK_j$.
\end{proof}

\subsection{A uniform gap outside the shortest shapes}

For a nonzero configuration $c$, meaning a finitely
supported integer vector, write $k(c)=\max\supp c$ and
$\diam(c)=\max\supp c-\min\supp c$. A translate of $P$
has entries $p_j$ at $i+j$, with $i\ge1$, and zero
elsewhere.

\begin{lem}\label{gap}
Suppose $a_{i+1}/a_i\to\eta>1$. With the conventions
of \eqref{wdef}, $\cP$ is finite and there are constants
$\gamma>0$ and $k_0$ such that
\begin{equation}\label{sep}
                    |c\cdot a|\ge\gamma a_{k(c)}
\end{equation}
whenever $k(c)\ge k_0$ and $\|c\|_1\le w$, except
possibly for translates of members of $\cP$.
\end{lem}

\begin{proof}
A monomial cannot vanish at $\eta$, and two distinct
powers have different absolute values. Thus $w\ge3$.
If there were arbitrarily large degrees in $\cP$, divide
the identities $P(\eta)=0$ by $\eta^{\deg P}$. Pass to
a subsequence with a fixed ordered list of nonzero
coefficients. Each distance from the highest power is
now either fixed or tends to infinity after further
extraction. The constant term disappears and the leading
term remains. After multiplication by a fixed power of
$\eta$ the limit gives a polynomial relation of mass
less than $w$, a contradiction.

If \eqref{sep} fails along unlisted configurations with
$k=k(c)$ tending to infinity and $|c\cdot a|/a_k\to0$,
make the same extraction from their supports.
At fixed distance $d$, $a_{k-d}/a_k\to\eta^{-d}$.
At diverging distance the ratio tends to zero by
eventual geometric growth. The resulting relation is
impossible for transcendental $\eta$. For algebraic
$\eta$ every coefficient must survive, by minimality of
$w$. The original configurations are then translates
of a single member of $\cP$ on the subsequence, again
a contradiction.
\end{proof}

When $\eta$ is transcendental we can take $w$ as large
as desired. All relations of any fixed bounded mass
have bounded largest index. This proves the claimed
consequence for cumulants, including eventual constancy
of the error. A finite initial segment need not have
strictly increasing frequencies in this argument.

\section{Perturbing powers of an algebraic number}

\subsection{How accurate can the approximation be?}

Fix an algebraic $\eta>1$ and a polynomial $P\in\cP$
of degree $d$. For a sequence of positive integers put
\[
           E_n=\max_{1\le i\le n}|a_i-\eta^i|,
           \qquad D_i=d_i(P).
\]
Since $P(\eta)=0$ we have $|D_i|\le w E_n$ for $i+d\le n$.

\begin{lem}\label{lower}
Suppose \eqref{ind} holds through order $2pw+2r$, where
$p\ge1$ and $r\ge0$ are integers. Then
\begin{equation}\label{lowercost}
                E_n\gg n^p(\log n)^r .
\end{equation}
\end{lem}

\begin{proof}
First take $r=0$. Choose $i_0$ beyond the supports of
all relations through mass $2pw$, using
Theorem~\ref{finite-rel}. The sums $\sum_{i\in A}D_i$
over $p$-element subsets of $[i_0,n-d]$ are distinct.
Indeed equality for $A\ne B$ gives the coefficient vector
of the nonzero polynomial
\[
                 P(X)\left(\sum_{i\in A}X^i-\sum_{i\in B}X^i\right)
\]
as a forbidden relation. These $\gg n^p$ integers lie
in $[-pwE_n,pwE_n]$. Thus $E_n\gg n^p$.

For $r>0$ increase $i_0$ for the larger mass and use
$A\subset[n/2,n-d]$. To each sum add $\sum_{j\in J}a_j$
for an $r$-element subset $J$ of $[i_0,\log n/\log\eta]$.
All the sums are distinct by the same argument, since
the two ranges of indices are disjoint for large $n$.
Their absolute values are at most $pwE_n+r(n+E_n)$.
This gives \eqref{lowercost}.
\end{proof}

If $|a_k-\eta^k|\le F(k)$ eventually, then
$E_n\le F(n)+O(1)$ for nondecreasing $F$. Taking
$p>C$ proves necessity in Theorem~\ref{cost}.

\subsection{A formula using successive moduli}

For $j\ge1$ put $M_j=2^{2^j}$, so $M_{j+1}=M_j^2$.
Let $2\le h_j\le j+1$ be nondecreasing integers tending
to infinity. Define
\[
    B_j=M_j^{3h_j},\qquad R_j=\prod_{i<j} M_i^{6h_i^2}.
\]
Take $a_k=k$ for $1\le k<4$. For $M_j\le k<M_{j+1}$ put
\begin{equation}\label{formula}
 a_k= R_{j+1}\left\lceil\frac{\eta^k}{R_{j+1}}\right\rceil
                     +R_j T_{j,k},\qquad
 T_{j,k}=\frac{(B_j k)^{h_j}-1}{B_j k-1}.
\end{equation}
The first term makes $a_k$ close to $\eta^k$. Reading
the second term modulo $R_{j+1}$ will give a system of
power sums in the first block met by a relation.

\begin{proof}[Proof of sufficiency in Theorem~\ref{cost}]
In a block write $M=M_j$, $h=h_j$. We have
\[
   T_{j,k}\le hM^{(3h+2)(h-1)},\qquad
   hT_{j,k}<M^{6h^2},\qquad R_{j+1}\le M^{12h^2}.
\]
For the last inequality use $\sum_{i\le j}2^i<2^{j+1}$.
The rounded multiple in \eqref{formula} is nondecreasing
even across blocks since each modulus divides the next.
The second term is strictly increasing within a block
and lies strictly below $R_{j+1}$ up to the next block.
This gives strict increase, also at $k=4$. Further,
\[
           0<a_k-\eta^k<2R_{j+1}\le 2 M^{12h^2}=\exp(o(k)).
\]
In particular $a_k/\eta^k\to1$. With $h_j=j+1$ we get
the unconditional error bound in the theorem.

No relation of mass at most $h$ can start in this
block. Reducing the relation modulo $R_{j+1}$ and
dividing by $R_j$ would give
\[
          \sum_{M\le k<M^2} c_k T_{j,k}=0\pmod{M^{6h^2}} .
\]
This is an integer equality by the bound on $hT_{j,k}$.
On expanding the geometric sum in powers of $B_j$ we
obtain coefficients $\sum c_k k^\ell$ for $0\le\ell<h$,
each of absolute value at most $hM^{2(h-1)}<B_j$.
Successive reductions modulo $B_j$ make them all zero.
The Vandermonde matrix on the distinct indices in the
block is invertible, since there are at most $h$ such
indices in the support. This contradicts the choice of
the first block.

If there were infinitely many relations of bounded mass,
extract a sequence with a fixed ordered list of coefficients
and each index either fixed or tending to infinity. Some
index must tend to infinity. The sum over the fixed indices
is divisible by $R_j$ for the first block $j$ containing
a moving index. As $j\to\infty$ this fixed sum must be zero.
The moving indices alone now give a relation excluded by
the preceding paragraph. Theorem~\ref{finite-rel} applies.

Finally choose $h_j$ to grow slowly enough that
$2M_j^{12h_j^2}\le F(M_j)$ for large $j$. For example take
the minimum of $j+1$ and
\[
   \max\left(2,\left\lfloor
    \sqrt{\max\left(0,\inf_{i\ge j}
             \frac{\log(F(M_i)/2)}{12\log M_i}\right)}
                         \right\rfloor\right).
\]
This has the required properties and completes the proof.
\end{proof}

\subsection{The cost through a fixed order}\label{fixed}

There is a sharp first transition at order $2w$. To
state a more general bound put $h'=2\lfloor h/2\rfloor$
and write $h'=sw+v$ with $0\le v<w$.

\begin{thm}\label{greedy}
For every $h\ge1$ there is a strictly increasing sequence
of odd positive integers with \eqref{ind} through order
$h$ and
\begin{equation}\label{gcost}
 E_n\ll_{\eta,h}
 \begin{cases}
           1,&s\le1,\\
           n^{s-1}(\log(2n))^v,&s\ge2.
 \end{cases}
\end{equation}
Thus bounded error suffices for $h<2w$, and
$E_n$ of order $n$ is optimal for $h=2w,2w+1$.
\end{thm}

We give details since the counting argument will also
control the full complex generating function. For an
integer $L\ge1$ split a configuration at every gap
strictly larger than $L$ between successive nonzero
positions. Call each resulting part a cluster. Its
shape records all its coefficients and their positions
relative to the last. For mass $m$ there are at most
$C_L^m$ shapes, by composition of $m$, choices of signs
and at most $m-1$ gaps of size at most $L$.

\begin{proof}
It suffices to avoid relations with large last index and
mass at most $h'$, since an odd number of odd summands
with signs cannot sum to zero. If $h'=0$, use fixed
precision rounding to odd integers with a strictly
increasing initial segment.

There are $\eps,\gamma>0$ depending only on $\eta,w$
such that whenever $|a_i/\eta^i-1|\le\eps$ throughout
a support of mass less than $w$, \eqref{sep} holds.
Indeed apply the extraction in Lemma~\ref{gap} first
to the powers $\eta^i$ themselves. The normalised
sums are uniformly bounded away from zero, and a
relative perturbation changes them, with denominator
$\eta^k$, by at most $w\eps$. Choose $\eps$ small enough
also to have $a_{i+1}\ge q a_i$ for a fixed $q>1$ when
both terms are this accurate.

Fix a sufficiently large $i_0$ and take $a_i=2i-1$ for
$i<i_0$. For $i\ge i_0$ require the above relative
precision, first rounding up to the next odd integer
until the construction below begins. We can assume
a common gap $q>1$ for the entire sequence, decreasing
it if necessary. Choose $L$ so large that
$h'q^{-L}<\gamma/2$. Call a cluster heavy if it has
mass at least $w$. A cluster of smaller mass is light
if its first index is at least $i_0$. All remaining
clusters have bounded last index and together admit
only a bounded number of choices. In a relation with
large last index $k$ the top cluster must be heavy.
Otherwise its contribution has modulus at least
$\gamma a_k$ and the remaining terms together give at
most $h'q^{-L}a_k$. This proves the claim if $s=0$.

For each sufficiently large $k$ we choose $a_k$ among
the odd integers in $[\eta^k,\eta^k+F_k]$, where $F_k$
will be a constant $A$ times the bound in \eqref{gcost}.
The starting index may depend on $A$ so that all choices
meet the relative precision. Suppose a choice causes
a relation of mass at most $h'$ ending at $k$. Fix
the $j\ge1$ heavy clusters and all the exceptional
bounded clusters. There are $O_{\eta,h}(k^{j-1})$ choices
since the last index of the highest cluster is fixed.
Replace $a_k$ in the relation by $\eta^k$. The light
clusters must now have a combined frequency within
$h' F_k$ of a prescribed real number $b$.

If $|b|>2h'F_k$ and there are light clusters, their
highest last index $l$ satisfies $a_l\asymp |b|$ by
\eqref{sep} and the gap $L$. This gives a bounded
number of choices for $l$ and for the shape. Subtract
the corresponding value from $b$ and continue. If
$|b|\le2h'F_k$ the same comparison gives $a_l\ll F_k$.
There are then $O(\log(2+F_k))$ choices for each
remaining position. The total mass left for light
clusters was at most $h'-jw$. Each completed configuration
forbids at most one value of $a_k$. Hence the number of
forbidden choices is
\[
           \ll_{\eta,h}\sum_{j=1}^s k^{j-1}
                           (\log(2+F_k))^{h'-jw}.
\]
All constants are independent of $A$ and the starting
index. For $s=1$ the bound is less than $A/3$ by making
$A$ large. For $s\ge2$ and $k$ sufficiently large in
terms of $A$, use $\log(2+F_k)\ll_h\log k$ and retain
the term $j=s$ as an upper bound up to constants.
Again choosing $A$ large leaves an available odd
integer. Choosing the first available value at each
step proves \eqref{gcost}. The lower bound at $h=2w$
is Lemma~\ref{lower} with $p=1$ and $r=0$.
\end{proof}

\subsection{An additional logarithm along a subsequence}

The $D_i$ in Lemma~\ref{lower} have a Sidon property of
order $p$ on a tail, even allowing repeated summands.
For even $p$ we can combine the corresponding infinite
Sidon set bound of Chen \cite[p.~326]{Chen} with the
extra $r$ terms of that lemma. We give the counting
argument for signed $D_i$ in their original order.
The use of disjoint dyadic blocks follows the approach
of T\'afula \cite[Theorem 1.1 and its proof]{Taf}.

\begin{prop}\label{logextra}
Under the hypotheses of Lemma~\ref{lower}, if $p$ is even,
\[
            \limsup_{n\to\infty}
            \frac{E_n}{n^p(\log n)^{r+1}}>0.
\]
\end{prop}

\begin{proof}
Suppose this limsup is zero. Fix $0<\alpha<1$ and let
$N$ be sufficiently large depending on $\alpha$. Set
$M=N^{p-1/2}$ and use the dyadic integers $m$ with
$N^{1-1/(4p)}\le m\le N$. For each such $m$ the sums
of $p/2$ distinct $D_i$ with $m\le i<2m$ lie in an
interval of length $\ll\alpha m^p(\log N)^{r+1}$ by
the supposition and the bound using $E_{2m+d}$.
Partition this interval into bins of length $M$.
Since $m^p\ge N^{p-1/4}$, there are at most
$C\alpha m^p(\log N)^{r+1}/M$ bins. By Cauchy's
inequality the number of ordered pairs of subsets
with sums in the same bin is at least
\[
           \frac{c M}{\alpha(\log N)^{r+1}} .
\]
Pairs sharing an index account for $O(m^{p-1})=o(M/(\log N)^{r+1})$.
The remaining differences are in $[-M,M]$. Each
determines the ordered pair formally by its positive
and negative indices before multiplication by $P$.

Take all these differences from all the blocks.
To each add any $r$ distinct terms $a_j$ with
$i_0\le j\le\log N/\log\eta$, where $i_0$ is chosen
as in Lemma~\ref{lower}. These additions are $O(N)$
by the assumed bound on $E_{\lfloor\log N/\log\eta\rfloor}$.
Every resulting integer determines all the choices.
Indeed a collision would give a relation of mass
at most $2pw+2r$ on the tail, and the low indices
are disjoint from the support of every product by $P$.
There are $\gg\log N$ blocks and $\gg(\log N)^r$
additions per difference. Thus $\gg M/\alpha$ distinct
integers lie in $[-2M,2M]$, with constants independent
of $\alpha$. This is impossible for small $\alpha$.
\end{proof}

The general upper and lower bounds for a fixed order
are not asserted to match beyond the first transition.

\section{Fourier expansion with a prescribed frequency}\label{Fourier}

\subsection{Separation hypotheses}

We now work with finite vectors $u$ as in
Theorem~\ref{tail}. It will be convenient to allow
a finite number of initial repetitions of the $a_i$.
Assume
\begin{equation}\label{had}
          a_i\le C_0 q^{i-k}a_k\qquad (i\le k),\qquad q>1.
\end{equation}
This holds in particular under a Hadamard gap, or if
the ratios tend to a number larger than one. The number
of $a_k$ in any interval $[x,Cx]$, counted with their
indices, is bounded in terms of $C_0,q,C$ for $x>0$.

Let $\cR$ be a set of configurations of mass $w\ge3$,
closed under negation and of uniformly bounded diameter.
Suppose \eqref{sep} holds for all nonzero configurations
of mass at most $w$ outside $\cR$ with $k(c)\ge k_0$.
Replace \eqref{Z} by
\begin{equation}\label{ZR}
       Z(x)=\sum_{c\in\cR} z_c\,e((c\cdot a)x),\qquad
       z_c=2^{-w}\prod_{i\in\supp c}\frac{u_i^{[c_i]}}{|c_i|!}.
\end{equation}
As before $\sum|z_c|\ll W$ by H\"older, since there are
only a bounded number of shapes. Lemma~\ref{gap} gives
exactly these hypotheses in the ratio limit setting,
with $\cR$ the translates of $\cP$.

For an arbitrary Hadamard sequence $a_{i+1}\ge q a_i$,
take $w=3$. At mass at most two,
$|c\cdot a|\ge(1-q^{-1})a_{k(c)}$. Take for $\cR$
all configurations of mass three with
\[
            |c\cdot a|<\tfrac12(1-q^{-1})a_{k(c)} .
\]
They have bounded diameter. A sufficiently large gap
would leave a top part of mass at most two, and a
bottom part too small to cancel even half its frequency.
All constants in this case can be taken to depend on
$q$ alone, apart from the stated weight and tilt bounds.

\subsection{Two estimates on different discs}

We first treat the case that all active indices satisfy
$\ell a_i\ge1$ on the given arc $J$. Throughout the
rest of this section write
\begin{align*}
    Q_b(z)&=\langle e(-b x)\exp(zS(x)-K(z))\rangle_J,\\
    M_b(z)&=\langle e(-b x)\exp(z^w Z(x))\rangle_J,\\
    \omega_J(d)&=\langle e(d x)\rangle_J .
\end{align*}
We will use
\begin{equation}\label{arcweight}
   |\omega_J(d)|\le \frac{2}{1+\ell |d|}.
\end{equation}
Testing every Fourier coefficient first on the full
circle and then summing absolute errors would lose
uniformity as $\ell$ tends to zero.

\begin{thm}\label{disc}
Under \eqref{had} and the separation hypotheses above,
for weights supported on $\ell a_i\ge1$ there are
$c_*,C>0$ independent of $J,b$ and the weights
such that for $|z|\delta\le c_*$,
\begin{equation}\label{bigdisk}
 |Q_b(z)-\omega_J(-b)|
    \le C\big(|z|\delta+|z|^w W\big)\exp(C|z|^w W).
\end{equation}
If $W$ stays bounded and $\delta\to0$, then for each
fixed $R<\infty$,
\begin{equation}\label{compact}
          \sup_{b\in\Z,\ |z|\le R}|Q_b(z)-M_b(z)|\ll_R\delta .
\end{equation}
The second estimate does not require $V\to\infty$.
\end{thm}

\begin{proof}
Write $\theta_i=u_i/|u_i|$ for $u_i\ne0$, and $\theta_i=1$
when $u_i=0$. The analogue of \eqref{exact} is
\begin{equation}\label{bessel}
 Q_b(z)=\sum_c \omega_J(c\cdot a-b)\prod_{i\in\supp c}
          \theta_i^{c_i}\frac{I_{|c_i|}(z|u_i|)}{I_0(z|u_i|)} .
\end{equation}
Only coordinates of nonzero weight need be used.
The product of absolutely convergent Fourier series is
legitimate. By the series for $I_j$, the contribution
in modulus of any part of mass $m$ is at most
\begin{equation}\label{absw}
                 (C|z|)^m\prod_i|u_i|^{|c_i|}
\end{equation}
with the product over this part. Indeed $I_0$ is bounded
away from zero on a fixed small disc and the numerator
for $j\ge1$ is $O(|z u_i|^j/j!)$ there.

Split into clusters as in Section~\ref{fixed}, with
$L$ larger than the diameter bound for $\cR$ and such
that
\[
                C_0 w\frac{q^{-L}}{1-q^{-L}}<\gamma/2 .
\]
In this proof a cluster is light if it has mass at
most $w$, is outside $\cR$ and has last index at least
$k_0$. All others are heavy. We sum \eqref{absw} in
two ways.

\subsect{Heavy clusters}
The sum of the majorants over all single heavy
clusters is bounded by
\begin{equation}\label{largeD}
                 D=C\big(|z|\delta+|z|^w W\big).
\end{equation}
For clusters ending below $k_0$, use the shape bound
$C_L^m$ and sum a geometric series. At mass $m\ge w$,
fix the shape. Of the $m$ factors of $|u_i|$ in
\eqref{absw}, keep any $w$, allowing repetitions,
and bound the others by $\delta$. H\"older over the
translates bounds the sum of the retained products
by $W$. Summing $(C'|z|)^m W\delta^{m-w}$ over $m\ge w$
gives the second term of \eqref{largeD} for small $c_*$.
All families of separated heavy clusters therefore
cost at most $\exp D$, without imposing a frequency.
Indeed each family of $j$ distinct clusters has $j!$
orderings. For nonempty families the bound is $D\exp D$.

\subsect{Light clusters}
Having fixed the heavy clusters, let $B$ be the
frequency $b$ minus their contribution. The light
clusters have some total frequency $B'$, tested
against $\omega_J(B'-B)$. For any nonempty family the
highest cluster, ending at $k$, contributes at least
$\gamma a_k$ in modulus. The others contribute
altogether less than $\gamma a_k/2$ by \eqref{had}
and the choice of $L$. Consequently
\begin{equation}\label{lightfreq}
                  \tfrac12\gamma a_k\le |B'|\le C' a_k .
\end{equation}
On the full circle this leaves a bounded number of
choices of $k$ since $B'=B$ is required. On an arc
we need to allow the other choices too.

Let $F$ be the supremum over integers $B$ of the
sum of the products of \eqref{absw} for nonempty
separated light families, each multiplied by
$|\omega_J(B'-B)|$. This is finite for a fixed row.
Call $k$ comparable if
$\gamma a_k/4\le|B|\le2C'a_k$. There are a bounded
number of comparable $k$ by \eqref{had}. For each,
sum over the bounded number of possible shapes of
the top cluster at cost $O(|z|\delta)$. Subtract
its frequency from $B$. The remaining family
contributes at most $1+F$, allowing the empty family.

For all other $k$, \eqref{lightfreq} gives
$|B'-B|\gg a_k$, so \eqref{arcweight} bounds the
test by $O(1/(\ell a_k))$. List the active indices
as $k_1<\cdots<k_r$. For $k=k_j$ we have
$\ell a_k\ge C_0^{-1}q^{j-1}$ since $\ell a_{k_1}\ge1$.
At each of the $j-1$ lower indices allow either no
cluster ending there or one of the bounded list
of shapes. Dropping separation in this last count
gives a total contribution from noncomparable $k$
at most
\[
     C |z|\delta\sum_{j\ge1} q^{1-j}
                         (1+C|z|\delta)^{j-1}
                      \ll |z|\delta .
\]
Thus $F\le C''|z|\delta(1+F)$ and $F\ll |z|\delta$
for small enough $c_*$. Extra restrictions from
the heavy clusters can only decrease this upper bound.
Combining the two estimates proves \eqref{bigdisk}.

\subsect{The surviving placements}
On $|z|\le R$ the heavy bound is now $O_R(1)$ for
the sum over families. Families meeting a light cluster
cost $O_R(\delta)$. The same bound holds for those
containing a heavy cluster outside $\cR$, by singling
out one such cluster. It either ends below $k_0$ or has
mass at least $w+1$, giving an extra $\delta$ in the
geometric series. For $c\in\cR$ the product in
\eqref{bessel} is $z^w z_c$ up to an error
$O_R(\delta^2|z_c|)$ by the series for the numerator
and denominator. Replacing all products by these
leading terms costs $O_R(\delta^2)$ in total, by
telescoping and the exponential bound.

The expansion of $\exp(z^w Z)$ counts all placements
with the factor $1/j!$ for an ordered list of $j$
clusters. Among separated placements this agrees
exactly with \eqref{bessel} after the replacements,
since the clusters are read uniquely from the support.
A repeated or incompatible pair has last indices at
bounded distance. The sum of $|z_c z_{c'}|$ over
such pairs is $O(\delta^w W)$, by paying $O(\delta^w)$
for one cluster and summing the other. The remaining
placements contribute a bounded exponential, since
$j(j-1)/j!=1/(j-2)!$. All errors hold with any
arc and test frequency, since the test has modulus
at most one. This proves \eqref{compact}.
\end{proof}

\section{Precise probabilities}\label{tails-sec}

We prove Theorems~\ref{tail} and~\ref{arcs} with the more general
hypotheses of Section~\ref{Fourier}. All estimates are
uniform for $t$ in a fixed compact subinterval of
$(0,\infty)$. We use the second estimate of
Theorem~\ref{disc} close to the saddle and the first
one up to frequencies of order $\delta^{-1}$.
We first suppose all active indices satisfy $\ell a_i\ge1$.

\subsection{Exponential tilting and a smoothing bound}

Let
\[
  \sigma=t\sqrt{K''(t)},\qquad Y=t(S-K'(t)),\qquad
  H(v)=K(t+itv)-K(t)-itvK'(t).
\]
Push the measure $\sigma e(-b x)\exp(tS(x)-K(t))\,dx/\ell$ on $J$
forward by $Y$ and call the result $\mu_b$.
Write $\mu_*$ for the analogous positive measure for
$\widetilde S$ with $b=0$. With the real line convention
$\widehat\mu(v)=\int e^{ivy}\,d\mu(y)$ we have
\begin{equation}\label{tilt}
    \widehat\mu_b(v)=\sigma e^{H(v)}Q_b(t+itv),\qquad
    \widehat\mu_*(v)=\sigma e^{H(v)} .
\end{equation}
For $g(y)=e^{-y}\ind_{\{y\ge0\}}$ the numerator and
denominator in \eqref{arcformula} are the integrals of
$g$ against $\mu_b$ and $\mu_*$ respectively, each
multiplied by $\exp(K(t)-tK'(t))/\sigma$.

The expansion of $\log I_0$ at zero gives
\[
          K''(z)=V/2+O(|z|^2\delta^2 V)
          \quad\text{for $|z|\delta$ sufficiently small}.
\]
Thus $\sigma\asymp\sqrt V$. Twice integrating along the
vertical segment gives $\Rea H(v)\le-c V v^2$ for
$|v|\le T=c_1/\delta$, where $c_1$ is sufficiently small.
For $|v|\le1$ the $Q_b$ are bounded by \eqref{compact}.
For $1\le |v|\le T$ use \eqref{bigdisk} and
\begin{equation}\label{WV}
                 W\le\delta^{w-2}V .
\end{equation}
Indeed $C|t+itv|^w W\le C'(\delta |v|)^{w-2} V v^2$,
so decreasing $c_1$ absorbs the exponential and the
polynomial factor. We conclude that
\begin{equation}\label{decay}
   |\widehat\mu_b(v)|+|\widehat\mu_*(v)|
               \ll\sigma e^{-c' V v^2}\qquad (|v|\le T).
\end{equation}

Take a nonnegative even Schwartz function $\rho$ of
integral one with Fourier support in $[-1,1]$ and
positive near zero. For instance square the inverse
transform of a real even smooth bump of positive
integral supported in $[-1/2,1/2]$, then normalise.
Write $\rho_T(y)=T\rho(Ty)$. By \eqref{decay} and
Fourier inversion,
\[
           \|\rho_T*\mu_0\|_\infty+\|\rho_T*\mu_*\|_\infty
                       \ll 1.
\]
Both positive measures thus give mass $O(T^{-1})$
to intervals of length $c_2/T$, and $O(|J|+T^{-1})$
to every interval $J$. Since $|\mu_b|\le\mu_0$, it
follows for $\mu=\mu_b,\mu_*$ that
\begin{equation}\label{smoothing}
 \left|\int g\,d\mu-\int (g*\rho_T)\,d\mu\right|\ll T^{-1}.
\end{equation}
In fact $|g(y)-g(y-h)|$ is bounded by the mass of its
variation measure on the closed interval between the
two points. Integrate first in $y$, giving a bound
$O(|h|+T^{-1})$ times the total variation of $g$,
and then against $\rho_T(h)\,dh$.

\subsection{Cancellation of the linear term}

By \eqref{tilt} and \eqref{smoothing},
$\int g\,d\mu_b-M_b(t)\int g\,d\mu_*$ differs by
$O(\delta)$ from
\begin{equation}\label{inversion}
 \frac1{2\pi}\int_{-T}^T
   \sigma e^{H(v)}\big(Q_b(t+itv)-M_b(t)\big)
                 \widehat g(-v)\widehat\rho(v/T)\,dv .
\end{equation}
For $1<|v|\le T$, subtract $\omega_J(-b)$ from both
terms inside the parentheses. By \eqref{bigdisk} and
$|M_b(t)-\omega_J(-b)|\ll W$ the absolute integrand
is bounded, up to a constant, by
\[
          \sigma e^{-c' V v^2}
                   \big(|v|\delta+|v|^w W\big)
\]
after shrinking $c_1$ if necessary. Its integral in
this range is $O(\delta)$ since $W\le\delta V$ and
$V\ge1$. Keeping this factor matters when $V$ tends
to infinity much more slowly than $\delta^{-1}$.

For $|v|\le1$ replace $Q_b$ by $M_b$ using
\eqref{compact}, at integrated cost $O(\delta)$.
Since $\|Z\|_\infty\ll W$ and $W$ stays bounded, we have
\[
          M_b(t+itv)-M_b(t)=iv A_b+O(W v^2),
          \qquad |A_b|\ll W .
\]
The remainder costs $O(W/V)$. The linear term integrates
to zero against the even function
$e^{-\sigma^2 v^2/2}\widehat\rho(v/T)$. To make this
replacement use $\widehat g(-v)=1/(1+iv)=1+O(|v|)$ and
\[
   |e^{H(v)}-e^{-\sigma^2 v^2/2}|
                \ll V|v|^3 e^{-c'' V v^2}.
\]
This follows from Taylor's formula with $K'''=O(V)$
on a fixed disc and integration along the segment
between the two exponents. The resulting errors are
$O(W/V)=O(\delta)$ by \eqref{WV}. We have proved
\begin{equation}\label{relative}
        \int g\,d\mu_b=M_b(t)\int g\,d\mu_*+O(\delta).
\end{equation}

\subsection{The independent probability}

For completeness the same inversion gives
\begin{equation}\label{iid}
             \int g\,d\mu_*=(2\pi)^{-1/2}+O(\delta+V^{-1}).
\end{equation}
Indeed outside $[-1,1]$ the smoothed integral is
exponentially small in $V$. Within this interval we can
use $K^{(j)}=O(V)$ on the tilt segment for $j=3,4$ and
write, with $B=t^3K'''(t)/6$,
\[
  e^{H(v)}=e^{-\sigma^2 v^2/2}(1-iB v^3)
          +O\big((V v^4+V^2 v^6)e^{-c'' V v^2}\big).
\]
First remove the fourth order remainder in $H$ along
a segment, then expand the imaginary cubic exponential.
Multiplying by $\widehat g(-v)=1-iv+O(v^2)$, the odd
terms integrate to zero. All other errors cost
$O(V^{-1})$ after multiplication by $\sigma$ and
integration. Replacing $\widehat\rho(v/T)$ by one
in the main term costs $O(1/(VT^2))$ by evenness.
The Gaussian integral and \eqref{smoothing} give
\eqref{iid}. This proves \eqref{saddle}.
Dividing \eqref{relative} by \eqref{iid} proves
\eqref{arcformula} for the high frequencies alone.
Finally $M_0(t)\ge\exp(-C t^w W)$, as $Z$ is real with
$\|Z\|_\infty\ll W$.

\subsection{Restoring the low frequencies}

For general weights, \eqref{had} gives
\[
     \sup_{x\in J}|S^-(x)-S^-(x_J)|
              \le 2\pi\delta\ell\sum_{a_i<1/\ell}a_i
              \ll\delta ,
\]
by summing backwards from the last low frequency.
Thus the two indicators for $S$ at $y$ and $S^+$
at $(K^+)'(t)$ agree except where
$|t(S^+-(K^+)'(t))|\le C\delta$. Use the positive
tilted measure $\mu_0$ for the high frequencies on
the arc. The interval bound preceding \eqref{smoothing}
makes its mass there $O(\delta)$. Undoing the tilt
costs a bounded factor there in addition to the common
prefactor, so \eqref{iid} gives an error $O(\delta)$
relative to the independent high frequency probability.
This proves Theorem~\ref{arcs} and completes
Theorem~\ref{tail} by taking $J=\T$.

\subsection{The end of the Gaussian range}

For a Hadamard sequence $a_{i+1}\ge q a_i$, use the
choice of $\cR$ at mass three in Section~\ref{Fourier}.
Write $Z_n$ for \eqref{ZR} with unit weights on $[1,n]$
and zero elsewhere, and $\Phi_{\rm G}$ for the standard
normal distribution function. For $1\le x\le C n^{1/6}$
take $s>0$ with $L'(s)=x/\sqrt{2n}$. Then for large $n$
\begin{equation}\label{gaussian}
 \frac{\Pp\{S_n\ge x\sqrt{n/2}\}}{1-\Phi_{\rm G}(x)}
      =\int_\T \exp(s^3 Z_n(u))\,du
             +O_{q,C}\left(\frac1{x^2}+\frac{x^4}n
                                      +\frac x{\sqrt n}\right).
\end{equation}
In fact $s=\sqrt{2/n}\,x+O_C(x^3/n^{3/2})$ and
$n(L(s)-sL'(s))=-x^2/2+O_C(x^4/n)$. For $x$ larger
than a fixed constant use Theorem~\ref{tail} at tilt
one with weights $s$, so $ns^3=O_C(1)$ and
$ns^2\asymp x^2$. The independent denominator
\eqref{saddle} has prefactor
$(s\sqrt{2\pi n L''(s)})^{-1}=(1+O_C(x^2/n))/(x\sqrt{2\pi})$.
Integration by parts in the Gaussian tail gives
\eqref{gaussian}. For bounded $x$ the estimate follows
by enlarging the constant.

Thus the ratio tends to one whenever $0\le x=o(n^{1/6})$.
For $x$ tending to infinity this follows from
$\|s^3 Z_n\|_\infty\ll_q ns^3=o(1)$. For bounded $x$
use the central limit theorem, which also follows by
\eqref{bigdisk} at fixed imaginary argument with weights
$\sqrt{2/n}$. At $x\sim c n^{1/6}$ for $c>0$ the three
examples in \eqref{examples} give the respective limits
\[
        \exp(c^3/(2\sqrt2)),\qquad I_0(c^3/(2\sqrt2)),\qquad 1.
\]
Here one can use the special choice of $\cR$ from
Lemma~\ref{gap} in \eqref{gaussian}, since the same
proof works with either choice.

\subsection{A transition on exponentially short arcs}\label{arc-ex}

Return to the three sequences of \eqref{examples}.
Take $0<t<2$, $\delta=n^{-1/3}$ and $y_n=nL'(t\delta)$.
For $m=\lfloor\alpha n\rfloor$, $0<\alpha<1$, consider
$J_n=[0,2^{-m}]$ and write $\Pp_{J_n}$ for normalised
length on this arc. For large $n$ the low indices
are exactly $1,\ldots,m-1$ and the high ones number
$r=n-m+1$. Put
\[
           h_n=y_n-(m-1),\qquad \tau=\frac{t-2\alpha}{1-\alpha}
\]
and write $\widetilde S_r$ for the unweighted sum on
$r$ independent phases. For $\alpha\ne t/2$ let
$\epsilon_0$ denote the sign of $\tau$. Then for all
three sequences
\begin{equation}\label{shrink}
     \frac{\Pp_{J_n}\{\epsilon_0(S_n-y_n)\ge0\}}
          {\Pp\{\widetilde S_r\ge |h_n|\}}
       =\exp\left(\frac{(1-\alpha)\tau^3}{8}\right)
                                                   +O_{t,\alpha}(\delta).
\end{equation}
Both probabilities tend to zero in this comparison.
If instead $m=\lfloor t n/2+\beta\sqrt n\rfloor$ with
fixed $\beta\in\R$, then
\begin{equation}\label{arcCLT}
    \Pp_{J_n}\{S_n\ge y_n\}
          \ \longrightarrow\
        \Phi_{\rm G}\left(\beta\sqrt{\frac{2}{1-t/2}}\right),
\end{equation}
with the same $\Phi_{\rm G}$ as in \eqref{gaussian}.

Indeed $L'(v)=v/2+O(v^3)$ as $v\to0$. For fixed
$\alpha\ne t/2$ the equation $rL'(t_n\delta)=|h_n|$
has a solution $t_n=|\tau|+O_{t,\alpha}(\delta^2)$
by $L''(0)=1/2$. Apply Theorem~\ref{arcs} with
$x_J=0$, weights $\epsilon_0\delta$ on $[1,n]$ and
tilt $t_n$. The denominator becomes the one in
\eqref{shrink} by symmetry. On $J_n$ every cosine
in the high frequency version of \eqref{residue}
is $1+O(n^2 2^{-2m})$ because the residues have
absolute value at most $n$. Thus
$Z^+=\epsilon_0(1-\alpha)/8+O_{t,\alpha}(1/n)$.
This proves \eqref{shrink}. The independent probability
tends to zero since $|h_n|/\sqrt r\to\infty$.

At the critical scale the sum of the first $m-1$
unweighted cosines is $m-1+O(1)$ uniformly on $J_n$.
The sum of the remaining $r$ cosines divided by
$\sqrt{r/2}$ tends to a standard normal under
$\Pp_{J_n}$. To see this use \eqref{bigdisk} at
$b=0$ with weights $\sqrt{2/r}$ on this range
and $z=iv$ for each fixed real $v$. The quotient
tends to one and the independent characteristic
function tends to $e^{-v^2/2}$. The continuity
theorem and $y_n=t n^{2/3}/2+O(1)$ give \eqref{arcCLT}.

\subsection{Optimality of the error}

Even for equal weights there can be no $o(\delta)$ in
\eqref{weighted} uniformly in $b$. Take a transcendental
ratio limit and $u_i=\delta=n^{-1/3}$ for $1\le i\le n$.
Here $Z=0$. On the event $S\ge K'(t)$, the average of
the $n$ cosines is at least $K'(t)/(n\delta)\sim t\delta/2$.
Thus some Fourier coefficient at a frequency $a_i$
has real part, relative to the independent probability,
at least $(t/2+o(1))\delta$, by \eqref{weighted} at zero.

For $b=0$ alone we exhibit a weighted example with
the same order of error. In this example $J=\T$.

\begin{prop}\label{optimal}
For $a_i=2^i$ and any fixed $t>0$ there is an array of
nonnegative weights as in Theorem~\ref{tail} such that
\[
  \frac{\Pp\{S\ge K'(t)\}}{\Pp\{\widetilde S\ge K'(t)\}}
       -M_0(t)=e^{t^3/8}\frac{t^4}{16}\,\delta+O_t(\delta^2).
\]
\end{prop}

\begin{proof}
Let $\delta=N^{-1}$ and begin with weights $\delta$
on the first $n=N^3$ powers of two. Denote this sum
by $B$ and its independent log generating function
by $K_B$. We claim that
\begin{equation}\label{next}
       \E e^{tB-K_B(t)}
             =e^{t^3/8}\left(1+\tfrac1{16}t^4\delta
                                        +O_t(\delta^2)\right).
\end{equation}
Use the proof of Theorem~\ref{disc} with $k_0=1$.
Indeed a configuration of mass at most three outside
the exact translates of $\pm(2-X)$ satisfies uniform
separation by the power of two argument of
Lemma~\ref{gap}, including bounded last indices.
Every selected cubic has frequency zero. A cluster
of mass at least five costs $O_t(n\delta^5)=O_t(\delta^2)$
in total, and two clusters of mass four cost
$O_t((n\delta^4)^2)$. With no such clusters the light
family must be empty. With one cluster of mass four,
any nonempty light family costs another factor
$O_t(\delta)$. Hence up to the stated error we need
only exact clusters of mass three and four.

The latter have the shapes $\pm(2+X-X^2)$. Indeed
two unordered powers of two are determined by their
sum, and splitting a single power into three smaller
ones requires halving it and then halving one summand.
Their total leading coefficient is
$(n-2)t^4\delta^4/16$. The cubics give
$(n-1)t^3\delta^3/8$. The Bessel replacements cost
$O_t(\delta^2)$ and incompatible pairs $O_t(\delta^3)$
as in the proof of \eqref{compact}. Exponentiating gives
\eqref{next}.

To carry this term over to a probability, first add
an independent sum $D$ of $N^{22}$ cosines with weight
$N^{-8}$ and independent phases. Write $K_D$ for its
log generating function and set $y=K_B'(t)+K_D'(t)$.
Uniformly for $|\beta|\le N^2$ we have
\begin{equation}\label{shifted}
 \Pp\{D\ge y-\beta\}
   =\frac{\exp(K_D(t)-t(y-\beta))}{t\sqrt{2\pi K_D''(t)}}
                           (1+O_t(N^{-2})).
\end{equation}
Indeed $|K_B'(t)|\le N^2$ and $K_D''\asymp N^6$ on
a compact neighbourhood of $t$. The saddle solving
$K_D'(t')=y-\beta$ is within $O_t(N^{-4})$ of $t$.
Apply \eqref{saddle} to $D$ at $t'$ and expand back
to $t$. The exponent changes by $O_t(N^6 N^{-8})$
and the relative change of the prefactor is $O_t(N^{-4})$
since $K_D'''=O_t(N^6)$. This proves \eqref{shifted}.
Average first at $\beta=B$, then at an independent-phase
copy of $B$. The ratio of probabilities for these two
sums is $\E e^{tB-K_B(t)}(1+O_t(N^{-2}))$.

Finally for each fixed $N$ put the new weights at
indices $n+jH$, $1\le j\le N^{22}$. As the integer
$H\to\infty$ the joint law of $x$ and these new phases
tends to product Haar measure. This follows by testing
characters, since the highest nonzero power dominates
every fixed combination of the preceding ones. The
boundary of the event in the product model has measure
zero by the continuous distribution of $D$. Take $H>1$
large enough that the ratio to the fixed, strictly
positive independent probability changes by at most
$N^{-2}$. The added weights contribute $N^{-2}$ to $W$
and $N^6$ to $V$, and they enter no adjacent pair.
Consequently $M_0(t)=\exp((1-1/n)t^3/8)$, proving
the proposition by \eqref{next}.
\end{proof}

\section{Multiplicity and cumulants}

\subsection{Which sequences give the independent tail?}

Retain the general hypotheses of Section~\ref{Fourier}.
Call an array admissible if
$\delta\to0$, $W$ stays bounded and $V\to\infty$.
For nonnegative weights set
\[
             B(u)=\sup_{b\in\Z}\widehat Z(b).
\]
Here all coefficients are nonnegative.

\begin{thm}\label{multiplicity}
For any fixed $t>0$ the following are equivalent.
\begin{enumerate}
\item Every admissible array of complex weights gives
$\Pp\{S\ge K'(t)\}/\Pp\{\widetilde S\ge K'(t)\}\to1$.
\item This holds for every admissible array of
nonnegative weights.
\item The residues have bounded multiplicity,
\begin{equation}\label{mult}
            \sup_{b\in\Z}\#\{c\in\cR:c\cdot a=b\}<\infty .
\end{equation}
\end{enumerate}
For a single admissible array of nonnegative weights
the necessary and sufficient condition is $B(u)\to0$.
Under \eqref{mult} and for complex weights, the error
in \eqref{weighted} is still $O(\delta)$ with the main
term replaced by $\ind_{\{b=0\}}$.
\end{thm}

\begin{proof}
Put $s=t^w$. For nonnegative weights,
\begin{equation}\label{lowerB}
 \tfrac12s^2 B(u)^2
    \le \int_\T \exp(s Z(x))\,dx-1
    \le s B(u)\exp(s\|\widehat Z\|_{\ell^1}).
\end{equation}
Every convolution power of $\widehat Z$ is nonnegative.
At zero the second power gives the lower bound by
symmetry. The upper bound follows by estimating one
factor in $\ell^\infty$ and all others in $\ell^1$.
This also bounds every Fourier coefficient of
$\exp(sZ)-1$ in modulus for complex weights if $B(u)$
is replaced by $\|\widehat Z\|_\infty$. Under \eqref{mult}
the latter is $O(\delta^w)$. Theorem~\ref{tail} and
\eqref{lowerB} prove the single array statement and
the sufficiency of \eqref{mult}.

If multiplicity is unbounded, for every $N$ we can
choose $N$ configurations of one residue with pairwise
disjoint supports. Indeed a given configuration can
meet only a bounded number of others because the mass
and diameter are bounded. Put $u_i=N^{-1/w}$ on their
union and zero elsewhere. Then $W\le w$,
$V\ge N^{1-2/w}$ and $B(u)\ge 2^{-w}/w!$. The lower
bound in \eqref{lowerB} proves necessity.
\end{proof}

Finitely many relations of mass at most $2w$ imply
\eqref{mult}. In fact for a fixed configuration, every
other one with the same residue differs from it by
such a relation. The third sequence in \eqref{examples}
shows that bounded multiplicity can hold in the presence
of infinitely many bounded mass relations. For
transcendental $\eta$ the main term is always
$\ind_{\{b=0\}}$. In particular this holds at every
weight $n^{-\alpha}$ on $1\le i\le n$ with
$0<\alpha<1/2$, by choosing $w$ with $\alpha w\ge1$.

\subsection{The leading cumulants}

Use $Z_n$ for the trigonometric polynomial \eqref{ZR}
with all weights on $[1,n]$ equal to one, and zero
elsewhere. It need not be bounded as $n$ varies.

\begin{thm}\label{cumulant}
For every fixed integer $m\ge1$,
\begin{equation}\label{cumdegree}
            \kt_m(S_n)-n\tK_m=O_m(n^{\lfloor m/w\rfloor}).
\end{equation}
For $j\ge1$ the term of highest possible order at mass
$jw$ is given by
\begin{equation}\label{cum}
       \kt_{jw}(S_n)-n\tK_{jw}
              =\frac{(jw)!}{j!}\kt_j(Z_n)+O_j(n^{j-1}).
\end{equation}
\end{thm}

\begin{proof}
In \eqref{exact} keep only degrees through $m$. Split
into clusters as in Theorem~\ref{disc}. For fixed $m$
there are only boundedly many shapes. Each heavy
cluster ending at or above $k_0$ costs at least $w$
units of mass and has at most $n$ possible positions.
The heavy clusters below $k_0$ have boundedly many
positions. Once all these choices are made,
\eqref{lightfreq} leaves $O_m(1)$ possibilities for
all the light clusters, since their total frequency
is prescribed. All coefficients through degree $m$
for each configuration are bounded in terms of $m$.
Thus $[z^m]\mathcal Q_n=O_m(n^{\lfloor m/w\rfloor})$.

At degree $jw$, to have $j$ freely placed heavy
clusters they must all have mass $w$, belong to
$\cR$ and use the leading Bessel monomials. They
exclude any other clusters. As in the proof of
\eqref{compact}, dropping the separation restriction
and allowing bounded initial positions adds
$O_j(n^{j-1})$ choices. Therefore
\[
           [z^{jw}]\mathcal Q_n=\frac1{j!}\int_\T Z_n(x)^j\,dx
                                  +O_j(n^{j-1}).
\]
Taking the formal logarithm preserves the bound
at degree $m$ by
$\sum_i\lfloor d_i/w\rfloor\le\lfloor m/w\rfloor$
for $\sum_i d_i=m$.
At degree $jw$ a product involving a positive degree
not divisible by $w$ loses at least one full power of
$n$. The remaining terms give precisely the coefficient
of $z^{jw}$ in $\log\int_\T \exp(z^w Z_n)\,dx$, up
to the indicated error. This proves both formulas.
\end{proof}

For $a_k=2^k+1$ we have $Z_n=(n-1)\cos(2\pi x)/8$.
In particular \eqref{cum} gives $45n^2/16+O(n)$
for the sixth cumulant, in agreement with the exact
formula of \cite[Theorem B]{AKP}. At every order
$6l$, $l\ge1$, we obtain
\[
     \kt_{6l}(S_n)=(6l)!\,\big([z^{2l}]\log I_0(z)\big)
                             (n/8)^{2l}+O_l(n^{2l-1}).
\]
The leading coefficient is nonzero and of sign $(-1)^{l-1}$. Indeed
$R(z)=-\frac{d}{dz}\log I_0(iz)$ satisfies
$R'=1-R/z+R^2$ by the series for $I_0$. With
$R(z)=\sum_{j\ge0}a_j z^{2j+1}$ we have
$a_0=1/2$ and $(2j+2)a_j=\sum_{p+q=j-1}a_p a_q$
for $j\ge1$. Thus every $a_j$ is positive.

\section{Rounded powers and correlations of signs}\label{examples-section}

\subsection{Which digits are visible?}

In \cite[Section 1.5, Problem 2]{AKP} the authors
single out $\lfloor\eta^i\rfloor$ for algebraic $\eta$.
Suppose $q,d\ge2$ are integers, $\eta=q^{1/d}$ and
$X^d-q$ is irreducible over $\mathbb Q$. In this
subsection $q$ denotes the integer base.
Then
\[
           w=q+1,\qquad \cP=\{\pm(q-X^d)\}.
\]
Indeed split a polynomial into residue classes of
powers modulo $d$. Independence of $1,\eta,\ldots,\eta^{d-1}$
forces each nonempty class to give an integer relation
among powers of $q$. After removing a common power,
the constant coefficient has absolute value at least
$q$ by reduction modulo $q$. Equality at total mass
$q+1$ requires just one other term and forces its
power to be one in base $q$.

Take $a_i=\lfloor\eta^i\rfloor$ and let $D_\ell(n)$
count the indices $1\le i\le n-d$ with
\[
              a_{i+d}-q a_i=\lfloor q\{\eta^i\}\rfloor=\ell .
\]
For $i=jd+r$, $0\le r<d$, this is the $(j+1)$st
digit after the point of $\eta^r$ in base $q$,
using the terminating expansion where applicable.
At $r=0$ it is always zero. With weights $n^{-1/w}$
on the first $n$ indices and $c_q=2^{-q}/q!$ we have
\begin{equation}\label{digitZ}
        Z(x)=c_q\sum_{\ell=0}^{q-1}\frac{D_\ell(n)}n
                                    \cos(2\pi\ell x).
\end{equation}

For one fixed $t>0$, the first $q-1$ nonconstant
cosine moments of $x$ conditional on $S\ge K'(t)$
determine these digit proportions up to $O_t(n^{-1/w})$.
More precisely let $C(x)$ be the vector of the cosines
at frequencies $1,\ldots,q-1$ and put
\[
                 \Phi(v)=\log\int_\T \exp(v\cdot C(x))\,dx.
\]
By Theorem~\ref{tail} and \eqref{digitZ} the conditional
expectation of $C$ is
$\nabla\Phi(v)+O_t(n^{-1/w})$ at
$v_\ell=t^w c_q D_\ell(n)/n$. On the compact box of
possible $v$ the Hessian is uniformly positive definite.
It is the covariance of $C$ under a density bounded
below by a positive constant, so the variance of
$u\cdot C$ is at least a constant times $\|u\|^2$
by orthogonality and minimisation over constants.
Integrating the Hessian on line segments shows that
the inverse of the gradient on this box is Lipschitz.
A closest point of its compact image to the measured
moments thus recovers the nonzero proportions to the
claimed accuracy. Their sum determines the remaining
one since $\sum_\ell D_\ell(n)=n-d$.

For $\eta=\sqrt2$, let $D$ count the ones in the
first $\lfloor(n-1)/2\rfloor$ binary digits after the
point of $\sqrt2$, for $n\ge2$. Then $D=D_1(n)$,
and for $s=t^3/8$ we find
\begin{equation}\label{sqrttail}
       \frac{\Pp\{S\ge K'(t)\}}{\Pp\{\widetilde S\ge K'(t)\}}
          = \exp\big(s(1-D/n)\big) I_0(sD/n)+O_t(n^{-1/3}).
\end{equation}
The main term is strictly decreasing in $D/n$ by
its integral representation. Thus convergence of
this quotient for a single $t>0$ is equivalent to
existence of the limiting frequency of ones in this
binary expansion. We have made no assumption on that
frequency. Theorem~\ref{cumulant} gives for the
unweighted sums
\[
  \kt_3(S_n)=\tfrac34(n-2-D)+O(1),\qquad
  \kt_6(S_n)=\tfrac{45}{16}D^2+O(n).
\]
The initial repetition of the frequency two is allowed
by \eqref{had}.

\subsection{Two separate inputs}

Let $A_k,B_k\in\{-1,1\}$ be two arbitrary sign
sequences. For finite probability weights $p_k$ with
$\max p_k\to0$, put
\[
        c_p=\sum_k p_k A_k B_k,\qquad \delta=(\max p_k)^{1/3},
        \qquad K(t)=2\sum_k\log I_0(t p_k^{1/3}).
\]
One tail probability can record this signed correlation
although the two sets of signs enter different terms
of the sum.

First take $a_i=2^i$, $\xi(1)=1$, $\xi(-1)=i$ with
$i$ here the imaginary unit. Use the weights
\[
       u_{3k}=p_k^{1/3}\xi(A_k),\qquad
       u_{3k+1}=p_k^{1/3}B_k
\]
and zero elsewhere, with indices $k\ge1$. Only these
adjacent pairs contribute to \eqref{Z}. As
$\xi(A_k)^2=A_k$, we have $Z=c_p/8$. The cubic mass
is two and $V=2\sum p_k^{2/3}\ge 2/\delta$. Thus
\begin{equation}\label{signphases}
      \frac{\Pp\{S\ge K'(t)\}}{\Pp\{\widetilde S\ge K'(t)\}}
                      =\exp(t^3 c_p/8)+O_t(\delta).
\end{equation}

There is also a version with positive weights and
no phase shifts. Put
\begin{align*}
 S_p(x)=\sum_{k\ge1}p_k^{1/3}\bigg(&
 \cos\left(2\pi\left(2^{3k}+\frac{1+A_k}{2}\right)x\right)\\
 &+\cos\left(2\pi\left(2^{3k+1}+1+B_k\right)x\right)\bigg).
\end{align*}
Fill the unused slots with $2^i$ of weight zero.
The frequency ratio tends to two. The residues
$2a_{3k}-a_{3k+1}=A_k-B_k$ give
\[
               Z(x)=\frac{1+c_p+(1-c_p)\cos(4\pi x)}{16}.
\]
The constants of Lemma~\ref{gap} are uniform here.
For the unperturbed powers the unlisted normalised
sums are uniformly separated from zero. At mass at
most three each unnormalised sum changes by at most
six, and the gap ratios have a common lower bound
larger than one. Consequently
\begin{equation}\label{signres}
 \frac{\Pp\{S_p\ge K'(t)\}}{\Pp\{\widetilde S\ge K'(t)\}}
   =\exp\left(\frac{t^3(1+c_p)}{16}\right)
      I_0\left(\frac{t^3(1-c_p)}{16}\right)+O_t(\delta).
\end{equation}
This expression is strictly increasing in $c_p$, by
differentiation inside the integral. The third cumulant
is exactly $3(1+c_p)/8$, since the only sums of two
active frequencies equal to a third are doublings
within one pair with $A_k=B_k$.

For example, with $\lambda(k)=(-1)^{\Omega(k)}$,
where $\Omega$ counts prime factors with multiplicity,
take
\[
  A_k=\lambda(k)\lambda(k+1),\qquad
  B_k=\lambda(3k+1)\lambda(3k+2),\qquad
  p_k=\frac{\ind_{\{U<k\le V_0\}}}{kH},\quad
  H=\sum_{U<k\le V_0}\frac1k .
\]
As $H\to\infty$ the error in \eqref{signphases} and
\eqref{signres} is $O_t(H^{-1/3})$ for $U\ge1$.
Vanishing of this logarithmic four-point correlation
is equivalent to a quotient tending to one in
\eqref{signphases} for one fixed $t>0$. The error
there controls the encoding of the correlation.
It supplies no rate for cancellation of the signs.

\subsect{Assistance and verification}
OpenAI Codex (GPT-6) was used for mathematical exploration,
proofs, drafting, internal review, literature comparisons
and finite checks. The proofs are independent of these
checks. The theorems have not been formally verified.
No independent human review is claimed.

\end{document}